\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Sharp finite-band continuation from vacuum pairing to particle scattering},
  hidelinks,
  pdfcreator={LaTeX}}

\title{Sharp finite-band continuation from vacuum pairing to particle scattering}
\author{Lin Tao\\[2pt]\small Independent Researcher, Shanghai, China\\
  \small\href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\enspace
  \href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
\hypersetup{pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\date{}

\allowdisplaybreaks[2]
\begin{document}
\maketitle
\begin{abstract}
A compactly supported mass perturbation of the massive Klein--Gordon field determines two first-Born blocks: vacuum pairing on a timelike sum band and particle transfer on a spacelike difference band. For explicit separated bands in \(1+1\) dimensions, measured in the physical shell norms, we give a sharp conditional stability law for real sources in a fixed \(H^3\) ball. Let \(M(\delta)\) be the supremum of the transfer norm when the pairing norm is at most \(\delta\). With \(L=\log(1/\delta)\) we prove
\[
 \lim_{\delta\downarrow0}\frac{\log L}{L}\log\frac{M(\delta)}{\delta}
 =\Gamma,
 \qquad \operatorname{arcosh}8\le\Gamma\le\operatorname{arcosh}16 .
\]
The constant is the supremum on the transfer band of a polynomial extremal function of the reflected pairing band. A compactly supported source construction from polynomial extremizers realizes the same constant as the upper bound. The result concerns complex Born kernels, not intensities or nonlinear scattering.
\end{abstract}
\section{Normalization and geometry}\label{normalization-and-geometry}

Use mass units \(m=1\), with \[
(\partial_t^2-\partial_x^2+1+\lambda V)\phi=0,\qquad
V\in C_c^\infty((-1,1)^2;\mathbb R),\quad
\sum_{|\gamma|\le3}\|\partial^\gamma V\|_2^2\le1 .
\] This fixes the \(H^3\) convention. Write \(P_p=(E_p,p)\),
\(E_p=\sqrt{1+p^2}\), \(d\mu(p)=dp/(4\pi E_p)\), \(u_p=e^{-iE_pt+ipx}\),
and \[
 F(\omega,k)=\int V(t,x)e^{i\omega t-ikx}\,dt\,dx.
\] Expand the free field with measure \(d\mu\) and modes
\(u_p,\bar u_p\), with commutator \(4\pi E_p\delta(p-q)\). Define the
blocks by expanding the outgoing annihilator in incoming annihilators
and creators, integrating both against \(d\mu(q)\). The KG projection
\(i\int\bar u_p\overleftrightarrow{\partial_t}\phi\,dx\) has derivative
\(-i\lambda\int\bar u_p V\phi\,dx\) by spatial integration by parts.
Integrating and inserting the incoming free field at order zero gives \[
 \alpha_1(p,q)=-iF(P_p-P_q),\qquad
 \beta_1(p,q)=-iF(P_p+P_q).
\] These are derivatives at \(\lambda=0\). In the unitarily equivalent
Lebesgue representation both kernels acquire \(1/(4\pi\sqrt{E_pE_q})\).
There is no unordered-pair factor in a kernel norm.

Choose ordered momentum products \[
 D=[1,2]\times[-2,-1],\qquad T=[3,4]\times[-4,-3].
\] Define \(B^2=\int_D|\beta_1|^2d\mu(p)d\mu(q)\),
\(A^2=\int_T|\alpha_1|^2d\mu(p)d\mu(q)\), and
\(M(\delta)=\sup_{V:\,B\le\delta} A\) within the stated ball. The
zeroth-order identity kernel has no support in \(T\). The norm of the full ordered kernel on \(D\) is the
data constraint. A count alone at general nonzero signal would not
supply complex kernel differences.

Put \(K_+=\{P_p+P_q:(p,q)\in D\}\), \(K=K_+\cup(-K_+)\), and
\(S=\{P_p-P_q:(p,q)\in T\}\). Then
\(K_+\subset[2\sqrt2,2\sqrt5]\times[-1,1]\) and
\(S\subset[-1,1]\times[6,8]\), with strict causal margins. The absolute
Jacobian in either case is \(v_p-v_q\ge\sqrt2\), \(v_p=p/E_p\). At fixed
spatial component, substituting \(q=k-p\) or \(q=p-k\) leaves an
interval on which energy is strictly increasing in \(p\). Thus each map
is one-to-one. The pushed measure on each image has density \[
 [16\pi^2 E_p E_q(v_p-v_q)]^{-1}
\] bounded above and below by positive constants. Write \(b(f),a(f)\)
for the corresponding weighted norms on \(K_+,S\). In particular
\(b(F)=B,\ a(F)=A\). Reality gives \(F(-z)=\overline{F(z)}\) for real
\(z\), which explains the reflected data set without adding
measurements.

\section{A finite-dimensional characterization of the
constant}\label{a-finite-dimensional-characterization-of-the-constant}

Use sup norms \(\|\cdot\|_X\) and total degree. Define \[
 R_n=\max_{\deg P\le n,\ \|P\|_K\le1}\|P\|_S,\qquad
 \Gamma=\sup_{n\ge1}n^{-1}\log R_n .
\] Complex coefficients are allowed. The maximum exists since \(K\) has
interior. At a maximizing target point, rotate the phase and take the
real part to obtain a real maximizer. Powers of a degree-\(d\) maximizer
give \(R_n\ge R_d^{\lfloor n/d\rfloor}\). Hence \(\log R_n/n\to\Gamma\),
even if maximizing points vary. Equivalently, \(\Gamma=\sup_{z\in S}V_K(z)\),
where \(V_K(z)=\sup_{n\ge1,\,\deg P\le n,\,\|P\|_K\le1}n^{-1}\log|P(z)|\)
is the pointwise polynomial extremal function \cite{Siciak}.
The two suprema commute.

For explicit bounds, \(T_n(k)\), the Chebyshev polynomial, gives
\(R_n\ge\cosh(n\operatorname{arcosh}8)\) since \((0,8)\in S\).
Conversely \[
 Q=[13/4,4]\times[-1/2,1/2]\subset K_+ .
\] Indeed at fixed \(|k|\le1/2\) the smallest energy sum is at most
\(\sqrt2+\sqrt{13}/2<13/4\), and the largest is at least
\(\sqrt5+\sqrt{13}/2>4\). Map Q to the square centered at zero with
coordinates \(((8\omega-29)/3,2k)\) in \([-1,1]^2\). Every target has
max norm at most 16 there. Restrict to the line from the center through
the target, parametrized by max norm, and apply the univariate Chebyshev
inequality on \([-1,1]\). This gives \(R_n\le T_n(16)\). Also any
admissible polynomial has monomial coefficient sum at most \(C^n\) for
\(n\ge1\). Indeed the tensor Chebyshev coefficients on Q are bounded by
4 by cosine orthogonality, and the recurrence \(T_{j+1}=2xT_j-T_{j-1}\)
after each fixed affine substitution costs at most exponentially in j.
The polynomial number of terms is absorbed in C.

For \(X=K_+\) or S, the corresponding weighted norm satisfies \[
 c n^{-2}\|P\|_X\le \|P\|_{L^2(X,w)}\le C\|P\|_X,\qquad n\ge1 .
\] Here is a boundary check. Both images admit solid sectors of uniform
positive radius and aperture based at every point and contained in the
image. On the original rectangles choose inward directions toward the
longer remaining half of each coordinate, with directions bounded away
from the quadrant edges. The maps extend smoothly with invertible
derivative to neighborhoods. On a finite cover the local inverses have
uniform first and second derivative bounds. Narrowing the transformed
cones and shortening the radius keeps the inverse rays inside the chosen
quadrants by Taylor's formula, with linear inward displacement
dominating quadratic error. At a maximum rotate the polynomial to
positive real value and use the real part on each sector ray. The
univariate Markov inequality on a length-r ray bounds the derivative by
\(2n^2\|P\|_X/r\). Thus at least half the maximum persists on area
\(\gtrsim n^{-4}\). The density bounds finish the claim.

\begin{theorem}\label{thm:stability}
For the real smooth drives supported in \((-1,1)^2\) with \(H^3\) norm
at most one and the ordered shell windows \(D,T\) above,
\[
 \lim_{\delta\downarrow0}
 \frac{\log\log(1/\delta)}{\log(1/\delta)}
 \log\frac{M(\delta)}{\delta}
 =\Gamma,\qquad
 \operatorname{arcosh}8\le\Gamma\le\operatorname{arcosh}16 .
\]
In particular, \(M(\delta)/\delta\to\infty\) and
\(M(\delta)/\delta^\theta\to0\) for every fixed \(0<\theta<1\).
\end{theorem}

\section{Upper bound}\label{upper-bound}

Taylor expand the exponential in the real phase through total degree n
to obtain \(P_n\). The support, \(L^1\) bound and fixed frequencies give
\[
 \|F-P_n\|_{K\cup S}\le e_n=2\,12^{n+1}/(n+1)! .
\] This uses the real-axis integral remainder and
\(|\omega t-kx|\le 12\). The truncation preserves Hermitian symmetry, so
\[
 A\le C[e_n+R_n n^2(\delta+e_n)] .
\] Take the first n on the decreasing tail with \(e_n\le\delta\).
Stirling's estimate and the preceding index give \(n\sim L/\log L\).
This proves the required limsup. In particular exact vanishing forces
zero transfer, but that alone gives no rate.

\section{Matching real drives}\label{matching-real-drives}

For each n take the real maximizer from Section 2. Split it into even
and odd parts under simultaneous inversion. Each has K norm at most one
by symmetry. At the maximizing point one part has magnitude at least
\(R_n/2\). Keep that part, multiplying by \(i\) if odd, and call the
result \(H_n\). Then \[
 H_n(-z)=\overline{H_n(z)},\quad \|H_n\|_K\le1,\quad
 \|H_n\|_S\ge R_n/2 .
\] This step avoids imposing a complex potential or losing a factor two
in degree.

Let \(\rho\) be the normalized nonnegative radial bump proportional to
\(\exp[-1/(1-4|y|^2)]\) for \(|y|<1/2\), zero elsewhere. Set \(N=n+4\),
\(\rho_N(y)=N^2\rho(Ny)\), and let \(g_n\) be the convolution of N
copies of \(\rho_N\). It is real smooth and supported in the closed
radius-\(1/2\) disk. Its transform is \(\widehat\rho(z/N)^N\) in our
convention. Evenness and \(1-\cos u\le u^2/2\) bound this between
\(1-C/N\) and 1 on \(K\cup S\) for large n, hence uniformly above
\(1/2\).

Define the actual unscaled drive \[
 W_n=H_n(i\partial_t,-i\partial_x)g_n .
\] Integration by parts gives transform \(H_n\widehat g_n\). The parity
phase makes every differential coefficient real. For any derivative of
order \(j\le n+3\), put one derivative on each of j distinct convolution
factors and reserve an undifferentiated factor for \(L^2\). Young's
inequality gives \[
 \|\partial^\gamma g_n\|_2\le N\|\rho\|_2
 (N\max_{l=1,2}\|\partial_l\rho\|_1)^j,\qquad |\gamma|=j .
\] There is no sum over assignments since a convolution derivative can
be taken on any single factor. The coefficient estimate now gives \[
 \|W_n\|_{H^3}\le \exp(n\log n+C_1 n),\quad
 B(W_n)\le C_0,\qquad A(W_n)\ge c n^{-2}R_n
\] for fixed constants, taking \(C_0\ge1\). The last inequality uses the
sector estimate on \(H_n\) and the pointwise lower bound on the bump
transform.

For \textbf{every} sufficiently small \(\delta\), use \[
 n=\lfloor L/\log L\rfloor,\qquad V_\delta=(\delta/C_0) W_n .
\] Indeed \(L-n\log n\ge n\log\log L\) eventually dominates \(C_1 n\).
Thus the drive satisfies the cap and \(B\le\delta\), while
\(A\ge c'\delta n^{-2}R_n\). Taking logarithms proves the matching
liminf. The same drive supplies both kernels at each noise level. For a
fully explicit sequence proving the strict barrier alone one can replace
the maximizer by \(T_n(k)\) with the same parity rule.

\section{Verification and scope}\label{verification-and-scope}

The proof needs no numerical extremizer or external data. To reproduce
the geometry bounds, the supplementary Python 3 script uses exact
rational upper or lower enclosures for the square roots. The analytical
bounds, not floating-point samples, control the full windows.

The result is conditional stability at zero for the linearized blocks.
For two real drives with complex kernel difference bounded by
\(\delta\), applying the result to half their difference gives the upper
bound \(2M(\delta/2)\), attained in the supremum by opposite drives.
Equal intensities away from zero do not imply close amplitudes. No
estimate here controls the higher Born terms relative to exponentially
small band signals at fixed coupling. The two-dimensional image and
positive Jacobian are essential to this proof.

\section{Relation to prior work}\label{relation-to-prior-work}

\begin{itemize}
\tightlist
\item
  Isaev and Novikov,
  \cite{IsaevCube}, §2 and
  §5, treat Chebyshev continuation from a cube and instability for
  reconstruction of the source. Their
  \cite{IsaevBall}, §§2--3,
  treats continuation from a ball and reconstruction under rapid decay.
  A small-data example with large source norm does not itself
  lower-bound a second fixed frequency band. The upper-bound mechanism
  here shares the familiar degree versus factorial balance.
\item
  Batenkov, Demanet and Mhaskar,
  \cite{BDM}, especially
  Theorem 2.2, prove sharp near-linear behavior for a one-dimensional
  soft extrapolation problem. The polynomial growth constant in our
  fixed-band geometry is the supremum of the (unregularized)
  Siciak extremal function \cite{Siciak} on the target set. The contribution here is the matching
  sharp correction between two curved, fixed mass-shell bands and the
  realization by real, compactly supported \(H^3\) sources. No priority
  claim for polynomial extrapolation is made.
\item
  Dereziński, \cite{Derezinski},
  §§2.3.3--2.3.4, especially the Born blocks following (2.103) and
  (2.105), gives the mass-perturbation benchmark in three spatial
  dimensions. The shell factors above were derived directly in one
  dimension. Franchino-Viñas and Mazzitelli,
  \cite{FVM},
  compute vacuum production for a time-dependent inhomogeneous delta
  mirror using the effective action. That singular mirror and integrated
  probability differ from the two smooth-drive shell blocks here.
\end{itemize}

\section*{Declarations}
\textbf{Funding.} None.

\textbf{Conflicts of interest.} None.

\textbf{Data availability.} No datasets were used. The supplementary
Python script verifies the rational geometry enclosures.

\textbf{AI assistance.} The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\end{document}